\documentclass[11pt,reqno]{amsart}
\usepackage{jaswal}
\RequirePackage{amsmath,amssymb,amsthm}
\theoremstyle{plain}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\renewcommand{\needspace}[1]{\Needspace*{#1}}
\newcommand{\R}{\mathbb{R}}
\newcommand{\E}{\mathbb{E}}
\newcommand{\thr}{1/20}

\begin{document}

\title[The antipodal kissing configuration in dimension five]{The antipodal kissing configuration in dimension five is unique}
\author{Manvir Jaswal}
\address{Toronto, Canada}
\email{\href{mailto:manvirjaswal@icloud.com}{manvirjaswal@icloud.com}}
\urladdr{\url{https://manvirjaswal.github.io}}
\date{December 26, 2026}
\hypersetup{pdftitle={The antipodal kissing configuration in dimension five is unique},pdfauthor={Manvir Jaswal},pdfkeywords={Kissing configuration, antipodal spherical code, line packing, D5 root system, semidefinite programming, four-point bound}}

\begin{abstract}
We prove that every antipodal kissing configuration of $40$ points in $\R^5$ is, up to an orthogonal map, the root system $D_5$ scaled to the unit sphere. Equivalently, up to orthogonal maps, the twenty lines spanned by $D_5$ are the only twenty lines in $\R^5$ at pairwise angles of at least $60^\circ$. The proof is computer-assisted and has two exact steps. Both concern the sum of $s^2(1-s^2)$ over the $190$ pairs of lines, where $s$ is twice the inner product of unit vectors spanning the two lines. A four-point semidefinite bound with a rational dual certificate shows that this sum is less than $0.0087$, where the linear programming and three-point bounds give only $40/7$. A local theorem, proved with an exact enumeration, then shows that a sum of at most $1/20$ forces the $D_5$ lines. With $368$ further exact certificates we show that a kissing configuration in $\R^5$ containing twenty points with pairwise inner products in $[-1/2,1/2]$ has at most $40$ points. It follows that a kissing configuration in $\R^5$ with $41$ or $42$ points has at most $15$ antipodal pairs.
\end{abstract}

\maketitle
\contents

\section{Introduction}\label{sec:intro}

A kissing configuration in $\R^n$ is a set of unit vectors any two of which have inner product at most $1/2$; its points are where nonoverlapping unit balls touch a central one. It is antipodal if it contains $-x$ with every $x$. An antipodal kissing configuration of $2m$ points is thus the same as $m$ lines through the origin at pairwise angles of at least $60^\circ$, or as $m$ unit vectors $y_1,\dots,y_m$ with $|\langle y_i,y_j\rangle|\le1/2$ for $i\ne j$.

In $\R^5$ the largest known kissing configurations have $40$ points, and by Tomar none has more than $43$~\cite{Tom26}. There are at least four such configurations of $40$ points up to isometry~\cite[Theorem~2.1]{CR26}. One is the root system $D_5$ scaled to the unit sphere, which for an orthonormal basis $e_1,\dots,e_5$ of $\R^5$ consists of the $40$ vectors $\pm(e_a\pm e_b)/\sqrt2$ with $1\le a<b\le5$; we call the twenty lines $\R(e_a\pm e_b)$ that they span the $D_5$ lines. The other three were found by Leech, by Sz\"oll\H{o}si and by Cohn and Rajagopal~\cite[\S2]{CR26}. Of the four, only $D_5$ is antipodal, and no antipodal kissing configuration in $\R^5$ has more than $40$ points, by Boyvalenkov~\cite{Boy93}. Anstreicher gave another proof~\cite[Table~1 and \S4]{Ans02}: the antipodal linear programming bound in $\R^5$ is $42$ points, a configuration attaining it would have a distance distribution that is not integral, and an antipodal configuration has an even number of points. Nyam-Osor asked whether $D_5$ is the only antipodal kissing configuration of $40$ points in $\R^5$, up to orthogonal maps~\cite[\S4]{NO26a}, and showed that if it is, then every kissing configuration of $41$ or $42$ points in $\R^5$ has at most $16$ antipodal pairs~\cite[\S3]{NO26a}. We prove that it is.

\needspace{4\baselineskip}
\begin{theorem}\label{thm:main}
Let $y_1,\dots,y_{20}$ be unit vectors in $\R^5$ with $|\langle y_i,y_j\rangle|\le1/2$ for all $i\ne j$. Then for some orthonormal basis $e_1,\dots,e_5$ of $\R^5$ the lines $\R y_1,\dots,\R y_{20}$ are the twenty lines $\R(e_a\pm e_b)$ with $1\le a<b\le5$. Equivalently, every antipodal kissing configuration of $40$ points in $\R^5$ is the image of the scaled root system $D_5$ under an orthogonal map.
\end{theorem}

For line packing~\cite[\S1]{CGKLT26} this means that the largest possible smallest angle among twenty lines in $\R^5$ is $60^\circ$, attained only by the $D_5$ lines. Twenty lines at $60^\circ$ are the best packing that Conway, Hardin and Sloane found~\cite[Table~4]{CHS96}, and Nyam-Osor proved that nineteen lines in $\R^5$ have a smallest angle less than $61.4905^\circ$~\cite{NOlines}. \Cref{thm:main} is the antipodal case of the conjecture of Cohn, de Laat and Leijenhorst that $D_5$ is an optimal spherical code; as they note, it is not the only code of $40$ points with minimal angle $60^\circ$~\cite[Table~6.1 and \S6]{CdLL24}.

\begin{theorem}\label{thm:size}
Let $C$ be a kissing configuration in $\R^5$ that contains twenty points with pairwise inner products in $[-1/2,1/2]$. Then $C$ has at most $40$ points.
\end{theorem}

So a kissing configuration in $\R^5$ with more than $40$ points, if there is one, contains no twenty points at pairwise angles between $60^\circ$ and $120^\circ$. Since one point from each of twenty antipodal pairs gives twenty such points, \cref{thm:size} shows again, without the bound of Boyvalenkov and Anstreicher, that an antipodal kissing configuration in $\R^5$ has at most $40$ points. Nyam-Osor proved that no kissing configuration of $43$ points in $\R^5$ contains twenty disjoint pairs $\{x_i,y_i\}$ such that all inner products among these forty points other than the $\langle x_i,y_i\rangle$ lie in $[-1/2,1/2]$~\cite[Theorem~A3]{NO26b}; \cref{thm:size}, applied to $x_1,\dots,x_{20}$, implies this.

\begin{corollary}\label{cor:pairs}
A kissing configuration $C$ in $\R^5$ with $41$ or $42$ points has at most $15$ antipodal pairs, that is, pairs $\{x,-x\}\subseteq C$.
\end{corollary}

\begin{proof}
Suppose that $C$ has at least sixteen antipodal pairs, and choose sixteen of them. If $x$ is in one of them and $y\in C$ is not $\pm x$, then $\langle x,y\rangle\le1/2$ and $\langle-x,y\rangle\le1/2$, so $\langle x,y\rangle\in[-1/2,1/2]$. On the at least nine points of $C$ outside the sixteen pairs, form the graph in which two points are joined when their inner product is less than $-1/2$. It has no triangle, since three unit vectors $x,y,z$ with pairwise inner products less than $-1/2$ would have $|x+y+z|^2<0$. As the Ramsey number $R(3,4)$ is $9$~\cite[\S3]{GG55}, four of these points are pairwise not joined. Together with one point from each of the sixteen pairs they are twenty points of $C$ with pairwise inner products in $[-1/2,1/2]$, which contradicts \cref{thm:size}.
\end{proof}

This is the scheme of Nyam-Osor~\cite[Theorem~1]{NO26b} and Kriebel~\cite{Kri26}, with \cref{thm:size} in place of the bound of $40$ for antipodal configurations. The bounds known before on the number of antipodal pairs were $17$ at $41$ points~\cite[Corollary~1.2]{Nis26} and at $42$ points~\cite[Theorem~1]{NO26b}, and $16$ at both, conditionally on \cref{thm:main}~\cite[\S3]{NO26a}; at $43$ points Nyam-Osor proved the bound $5$~\cite[Corollary]{NOcap}. The argument stops at $15$: to exclude fifteen pairs it would need five pairwise unjoined points among the at most twelve points outside them, and $R(3,5)=14$~\cite[\S3]{GG55}.

\subsection{The deficit}\label{sec:intro-deficit}

For $Y=(y_1,\dots,y_{20})$ as in \cref{thm:main}, put
\begin{equation}\label{eq:deficit}
d(s)=s^2(1-s^2),\qquad D(Y)=\sum_{1\le i<j\le20}d\bigl(2\langle y_i,y_j\rangle\bigr).
\end{equation}
Each term is nonnegative, and it vanishes exactly when $\langle y_i,y_j\rangle$ is $0$ or $\pm1/2$. We call $D(Y)$ the deficit of $Y$. The $D_5$ lines have deficit $0$. Conversely, if $D(Y)=0$, the vectors $\sqrt2\,y_i$ generate a root lattice of rank at most $5$ with at least $40$ roots, which can only be $D_5$ (\cref{sec:local-lines}), as in Anstreicher's proof of uniqueness for $D_4$~\cite[Theorem~3]{Ans02}. We prove that every $Y$ has a small deficit, and that a small deficit forces the $D_5$ lines.

The linear programming bound applies to the deficit and gives $D(Y)\le40/7$ at once. Let $P_2(t)=(5t^2-1)/4$ and $P_4(t)=(21t^4-14t^2+1)/8$ be the Gegenbauer polynomials of degrees $2$ and $4$ for the sphere $S^4$, normalized by $P_k(1)=1$, and put $S_k(Y)=\sum_{i,j=1}^{20}P_k(\langle y_i,y_j\rangle)$, the diagonal included. Then $S_k(Y)\ge0$, with $S_2(Y)=S_4(Y)=0$ exactly when the $40$ points $\pm y_i$ form a spherical $4$-design~\cite{DGS77}, and then, as they are antipodal, a $5$-design. Since $d(2t)=4t^2-16t^4=-4/7-(16/3)P_2(t)-(128/21)P_4(t)$, summing over all ordered pairs, the diagonal included, gives for any twenty unit vectors in $\R^5$
\begin{equation}\label{eq:4075}
D(Y)=\frac{40}{7}-\frac83\,S_2(Y)-\frac{64}{21}\,S_4(Y).
\end{equation}
Hence $D(Y)\le40/7$, with equality exactly when $\{\pm y_i\}$ is a spherical $4$-design. The linear programming bound for the deficit and the three-point bound of Bachoc and Vallentin~\cite{BV08}, in the form of Cohn and Woo for a fixed number of points~\cite[pp.~941--942, Theorem~6]{CW12} applied to the $40$ points $\pm y_i$ (or~\cite[Theorem~8]{CW12}, applied to the twenty lines), both equal $40/7$ at every degree at least $4$ (\cref{prop:witness}), which is why our bound looks at four points. Nyam-Osor showed that the linear programming bound cannot decide whether $D_5$ is unique, at any degree, and found in floating point that the three-point bound with blocks of degree $6$ and $8$ cannot prove that $S_2(Y)=0$~\cite[\S7]{NO26b}.

By~\eqref{eq:4075}, a bound $D(Y)\le40/7-\varepsilon$ with $\varepsilon>0$ says that $\frac83S_2(Y)+\frac{64}{21}S_4(Y)\ge\varepsilon$ for all twenty lines at angles of at least $60^\circ$ in $\R^5$. A relaxation can prove such a bound only if it excludes the distance distribution of a forty-point $4$-design with inner products in $\{-1\}\cup[-1/2,1/2]$, and by \cref{thm:main} no configuration has that distance distribution. The distribution of pairs and triples in \cref{app:witness} is one that both bounds allow.

Up to the factor $-16$, $d(2t)$ is the polynomial $t^2(t^2-1/4)$ of the quartic two-point bound for lines of Delsarte, Goethals and Seidel~\cite{DGS75}, in the form of~\cite[\S3]{Kaw26}. For $m$ unit vectors in $\R^5$ with pairwise inner products in $[-1/2,1/2]$, the same expansion bounds the sum of the $d(2\langle y_i,y_j\rangle)$ over pairs by $2m(21-m)/7$; as the sum is nonnegative, $m\le21$, which is the special bound of~\cite[Example~8.4]{DGS77}. The $D_5$ lines have $S_2=0$ and $S_4=15/8$, the largest value compatible with~\eqref{eq:4075} and $D(Y)\ge0$, so in the sense of~\eqref{eq:4075} they are as far from a $4$-design as twenty lines at angles of at least $60^\circ$ can be. For the number of lines in $\R^5$ at angles of at least $60^\circ$, Kawakami proved that the all-degree two-point and three-point bounds both equal $21$~\cite[Theorem~3, Table~2 and Proposition~7]{Kaw26}.

\subsection{The four-point bound}\label{sec:intro-bound}

Our bound looks at four lines at a time. Choose four of the twenty lines, uniformly among ordered quadruples of distinct lines, take a unit vector on each with independent random signs, and let $x\in[-1,1]^6$ be the vector of twice their six inner products. Then $D(Y)=190\,\mathbb{E}\,d(x_{12})$, where $x_{12}$ is twice the inner product of the first two vectors. The bound is the four-point bound of de Laat, Machado, Oliveira and Vallentin~\cite[(1) and \S2]{dLMOV22}, in which a kernel in two points must be positive semidefinite once at most two further points are fixed. We use its form for a fixed number of lines, the anchored relaxation with which Kawakami bounded the number of lines~\cite[\S4.1]{Kaw26}. We call the first two of the four lines the anchors. The main constraints are anchored kernels. Given the anchors, a Gegenbauer kernel on the parts of the vectors orthogonal to both anchors, to one anchor or to neither, with weights that are polynomials in the inner products with the anchors, gives a positive semidefinite matrix when averaged over the other eighteen lines (\cref{sec:program-kernels}); orthogonal to both anchors, these are the kernels of Musin~\cite[Corollary~3.2]{Mus14}. The other constraints are the Delsarte inequalities $S_2(Y)\ge0$ and $S_4(Y)\ge0$ and the positive semidefiniteness of moment matrices of $x$ and of localizing matrices in the sense of Lasserre~\cite{Las01} (\cref{sec:program-moments}). The moments of $x$ of degree at most $16$ are the variables of the resulting semidefinite program. Kawakami excludes $21$ lines with one quartic test in the anchored relaxation~\cite[Proposition~7]{Kaw26}; our program has the deficit as its objective, goes to degree $16$, puts weights on the anchors themselves, and adds the localizing matrices. A rational certificate obtained from an approximate dual solution gives the following bound.

\begin{theorem}\label{thm:bound}
Let $y_1,\dots,y_{20}$ be unit vectors in $\R^5$ with $|\langle y_i,y_j\rangle|\le1/2$ for all $i\ne j$. Then
\[
D(Y)<0.008622.
\]
\end{theorem}

This lowers the bound on the deficit from $40/7=5.714\ldots$ to less than $0.0087$, almost six times below the threshold $\thr$ of the next theorem. No exact optimal solution is needed, as it would be for a uniqueness proof from a sharp bound~\cite[\S1]{DdLM21}, since \cref{thm:bound} only has to fall below that threshold; the certificate gives dual matrices that are positive semidefinite by construction and adds the residual of the dual equations to the bound. Degree $16$ is where we found a certificate below the threshold. With moments of degree at most $10$ or $12$ the same program has numerical optimum $40/7$, and with degree at most $14$ about $4.684$; at degree $14$ we give a certificate for $D(Y)<4.685$~\cite{Record}. At degree $16$ the numerical optimum is $0$, the deficit of the $D_5$ lines, to within $10^{-6}$, at moments within $10^{-8}$ of theirs, so the four-point bound appears to be sharp there; we do not prove this. It becomes about $4.78$ without the anchored kernels for $n=3$ (\cref{sec:program-kernels}) and $40/7$ without both the moment and the localizing matrices, while leaving out the Delsarte inequalities, the weights on the anchors, the kernels for $n=4$, those for $n=5$, the moment matrix or the localizing matrices, one family at a time, keeps it below $10^{-5}$. With moments of degree at most $16$ but anchored kernels only for $l\le6$ and triples with $i+j\le6-l$, a certificate~\cite{Record} still gives $D(Y)<0.0205$, below the threshold $\thr$ of \cref{thm:local}.

Four-point bounds were computed by de Laat for the energy of five points on $S^2$, with the number of points fixed as in the anchored relaxation~\cite{dL20}, and by de Laat, Leijenhorst and de Muinck Keizer as the second level of the Lasserre hierarchy for spherical codes~\cite{dLLdMK24}, which gives Tomar's bound of $43$~\cite{Tom26}; that level bounds the size of a code by a positive semidefinite kernel on sets of at most two points. Although the anchors range over a continuum of positions, our program has finitely many constraints, since the inner product of the two anchors enters as a polynomial weight and the others enter through the moments of $x$.

\subsection{The local theorem}\label{sec:intro-local}

Optimal kissing configurations are unique in dimensions $8$ and $24$ by Bannai and Sloane~\cite[Theorems~8 and~22]{BS81} and in dimension $4$ by de Laat, Leijenhorst and de Muinck Keizer~\cite[Theorem~5.3]{dLLdMK24}, and Anstreicher proved that $D_4$, $E_6$ and $E_7$ are unique among antipodal ones~\cite[Theorems~3, 5 and~7]{Ans02}. Each of these proofs starts from a bound that the configuration attains, the linear programming bound of Delsarte, Goethals and Seidel~\cite{DGS77}, its antipodal form or the second level of the Lasserre hierarchy, and complementary slackness then fixes the inner products. In dimension $5$ the antipodal linear programming bound is $42$ points, not $40$, and the bound we prove is not sharp either; a local theorem takes the place of complementary slackness. Cohn and Kumar's proof that the Leech lattice is the unique densest lattice in $\R^{24}$ also combines a bound that is not sharp with a local argument~\cite[\S2]{CK09}, and we round a nearly extremal Gram matrix to one with prescribed entries as in B\"or\"oczky and Glazyrin~\cite[Lemma~2.2 and Theorem~5]{BG24}. Here the four-point bound brings the deficit from $40/7$ below the threshold of the local theorem. Our local theorem asks that one sum over all pairs be small, with no matching of the lines with the $D_5$ lines in advance and no bound on each inner product beyond $|\langle y_i,y_j\rangle|\le1/2$. The local rigidity theorem of Nyam-Osor asks instead that each inner product be within $49/10000$ of $0$ or $\pm1/2$~\cite[Theorem~6(3)]{NO26b}. As conditions on the $190$ inner products neither implies the other, since a deficit of at most $\thr$ allows one of them to be $0.11$, while inner products within $49/10000$ of $\pm1/2$ at the $120$ pairs at angle $60^\circ$ allow a deficit above $2$.

\begin{theorem}\label{thm:local}
Let $y_1,\dots,y_{20}$ be unit vectors in $\R^5$ with $|\langle y_i,y_j\rangle|\le1/2$ for all $i\ne j$. If $D(Y)\le\thr$, then the conclusion of \cref{thm:main} holds.
\end{theorem}

Since $0.008622<\thr$, \cref{thm:bound,thm:local} give \cref{thm:main}, and their proofs, in \cref{sec:program,sec:certificate} and in \cref{sec:local,sec:enumeration}, can be read independently.

The proof of \cref{thm:local} rounds the doubled Gram matrix $T=(s_{ij})$, where $s_{ij}=2\langle y_i,y_j\rangle$, to the symmetric matrix $M$ with diagonal $2$ whose off-diagonal entry is $0$ where $|s_{ij}|<1/\sqrt2$ and the sign of $s_{ij}$ otherwise. The cut is where $s^2=1-s^2$, so that each squared off-diagonal entry of $T-M$ is at most $2d(s_{ij})$ and $\|T-M\|_F^2\le4D(Y)$, and $T$ is positive semidefinite of rank at most $5$. So $M$ is close to such a matrix, and by Weyl's inequalities $M+rI$ is positive definite and $M-rI$ has at most five positive eigenvalues for every $r>2D(Y)^{1/2}$. If the lines are ordered so that the first $n$ of them carry at most the fraction $n(n-1)/380$ of the deficit, their share by number of pairs, conditions of this kind, with smaller $r$, hold for every leading principal submatrix of $M$, and they allow an exact enumeration. Building $M$ one row at a time, up to simultaneous signed permutations of rows and columns, we find that only one matrix of order $20$ survives, and that it satisfies $M^2=8M$ (\cref{sec:enumeration}). Then $M$ is positive semidefinite of rank $5$, and $M/2$ is the Gram matrix of twenty lines in $\R^5$ at angles $60^\circ$ and $90^\circ$, which are the $D_5$ lines. So the enumeration matches the lines with the $D_5$ lines, from the one sum $D(Y)$. Finally, $T=M$: once the lines are matched, this is a case of the local rigidity theorem of Nyam-Osor~\cite[Theorem~6(2)]{NO26b}, which we prove along his lines (\cref{sec:local-rigidity}).

\subsection{The bound of forty points}\label{sec:intro-organization}

In \cref{thm:size} the twenty points lie one on each $D_5$ line, by \cref{thm:main}. Up to signed permutations of the coordinates there are $368$ ways to choose their signs, and for each an exact certificate, a two-point bound with a kernel that is not invariant under rotations, shows that at most twenty further points fit (\cref{sec:size}).

\subsection{Computations}\label{sec:intro-computations}

A numerical dual solution for \cref{thm:bound} was found with a primal-dual interior-point method with Nesterov--Todd scaling, written for this program, and rounded to the certificate of \cref{sec:certificate} after a least-squares correction of its factors, and the certificates for \cref{thm:size} were found by a numerical fit with a log-determinant penalty and rounded to integers. The bound of \cref{thm:bound} and the enumeration of \cref{sec:enumeration} are checked in exact arithmetic by two Python programs that use only the standard library. The certificate and both programs are deposited at Zenodo~\cite{Record}, with the certificates for \cref{thm:size}, a program that checks them in exact arithmetic and one that checks that the $368$ choices of signs represent all of them up to signed permutations, a program for the exact checks of \cref{app:witness} and one for the counts of \cref{sec:enumeration} on its lists. The deposit has $387$ files, $65$~MB in all, and on one thread the checks take about half an hour, nearly all of it for the $368$ certificates; the enumeration takes $15$ seconds. \Cref{thm:main} is formalized in Lean~4 with Mathlib~\cite{Lean}, building on the formalization that accompanies~\cite{CGKLT26}.

\section{The four-point program}\label{sec:program}

The variables of the semidefinite program behind \cref{thm:bound} are the moments of the inner products among four random lines of the system, and its constraints are matrices of such moments that are positive semidefinite for every system as in \cref{thm:main}; \cref{app:validity} proves that they are.

\subsection{Four random lines}\label{sec:program-lines}

In this section and the next, $Y=(y_1,\dots,y_{20})$ consists of unit vectors in $\R^5$ with $|\langle y_i,y_j\rangle|\le1/2$ for $i\ne j$. Choose an ordered quadruple $(i_1,i_2,i_3,i_4)$ of distinct indices uniformly at random and, independently, signs $\epsilon_1,\dots,\epsilon_4\in\{\pm1\}$ uniformly at random, and put $v_k=\epsilon_ky_{i_k}$. The six random variables
\[
x_{kl}=x_{lk}=2\langle v_k,v_l\rangle,\qquad 1\le k<l\le4,
\]
lie in $[-1,1]$. We write $x$ for the vector of all six, $x^u$ for the monomial with exponent vector $u\in\mathbb{Z}_{\ge0}^6$, and $\E\,p$ for the expectation of a polynomial $p$ in $x$. It helps to think of $1,2,3,4$ as the vertices of a complete graph whose edge $kl$ carries $x_{kl}$; the degree of a monomial at the vertex $k$ is the sum of its exponents at the three edges through $k$. The Gram determinant
\[
\Delta=\det\bigl(\langle v_k,v_l\rangle\bigr)_{k,l=1}^{4}
\]
is a polynomial of degree $4$ in $x$, and $\Delta\ge0$. Since the pair $(i_1,i_2)$ is uniform among the $380$ ordered pairs of distinct indices and $d$ is even, the definition~\eqref{eq:deficit} gives
\begin{equation}\label{eq:objective}
D(Y)=190\,\E\bigl(x_{12}^2-x_{12}^4\bigr).
\end{equation}

\begin{lemma}\label{lem:symmetry}
Let $p$ be a polynomial in $x$. If every monomial of $p$ has odd degree at some vertex, then $\E\,p=0$. If $p'$ is obtained from $p$ by a permutation $\sigma$ of the vertices, that is, by substituting $x_{\sigma(k)\sigma(l)}$ for $x_{kl}$, then $\E\,p'=\E\,p$.
\end{lemma}

\begin{proof}
Replacing $\epsilon_k$ by $-\epsilon_k$ changes the sign of every monomial of odd degree at $k$ and does not change the joint distribution of $v_1,\dots,v_4$. Neither does a permutation of $v_1,\dots,v_4$.
\end{proof}

The variables of the program are numbers $m_u$ in place of the moments $\E\,x^u$ with $|u|\le16$, subject to $m_0=1$ and to the relations of \cref{lem:symmetry}: $m_u=0$ if $x^u$ has odd degree at some vertex, and $m_u$ depends only on the orbit of $x^u$ under the permutations of the vertices. This leaves $557$ variables. The objective, to be maximized, is the right side of~\eqref{eq:objective}, and each constraint asks that a matrix $\E\,\Gamma$ be positive semidefinite, where $\Gamma$ is a matrix of polynomials of degree at most $16$ in $x$, so that $\E\,\Gamma$ is linear in the variables.

\subsection{Anchored kernels}\label{sec:program-kernels}

The main constraints treat $v_1$ and $v_2$ as anchors. For $n=3,4,5$ let $\pi_n$ be the orthogonal projection of $\R^5$ onto the subspace
\[
W_3=\{v_1,v_2\}^\perp,\qquad W_4=v_1^\perp,\qquad W_5=\R^5
\]
of dimension $n$; the vectors $v_1$ and $v_2$ are linearly independent since $|\langle v_1,v_2\rangle|\le1/2$. Put $\rho_3=1-\langle v_1,v_2\rangle^2=1-x_{12}^2/4$ and $\rho_4=\rho_5=1$. For $l\ge0$ let $P_l^{(n)}$ be the Gegenbauer polynomial of degree $l$ for the sphere $S^{n-1}$, normalized by $P_l^{(n)}(1)=1$, and for $v,w\in\R^5$ put
\begin{equation}\label{eq:kernel}
K_l^{(n)}(v,w)=\rho_n^l\,|\pi_nv|^l\,|\pi_nw|^l\,P_l^{(n)}\biggl(\frac{\langle\pi_nv,\pi_nw\rangle}{|\pi_nv|\,|\pi_nw|}\biggr),
\end{equation}
read as $0$ if $l\ge1$ and $\pi_nv$ or $\pi_nw$ is zero; we put $K_0^{(n)}=1$ everywhere, also where $\pi_nv$ or $\pi_nw$ is zero. For fixed anchors this is a positive semidefinite kernel on $\R^5$ (\cref{lem:gegenbauer}). It is a polynomial in $\rho_n|\pi_nv|^2$, $\rho_n|\pi_nw|^2$ and $\rho_n\langle\pi_nv,\pi_nw\rangle$, and these are polynomials in the inner products among $v_1$, $v_2$, $v$ and $w$ (\cref{lem:projections}); the factor $\rho_3^l$ clears the denominator $\rho_3$ of the projection onto $W_3$. So for $v,w\in\{v_1,\dots,v_4\}$, $K_l^{(n)}(v,w)$ is a polynomial in $x$ of degree at most $(6-n)l$. For instance, $K_l^{(5)}(v_3,v_4)=P_l^{(5)}(x_{34}/2)$; the kernel $K_l^{(4)}(v_3,v_4)$ is formed from $4\langle\pi_4v_3,\pi_4v_4\rangle=2x_{34}-x_{13}x_{14}$ and $4|\pi_4v_3|^2=4-x_{13}^2$; and $K_l^{(3)}(v_3,v_4)$ is formed from
\begin{align*}
8\rho_3\langle\pi_3v_3,\pi_3v_4\rangle&=(4-x_{12}^2)\,x_{34}-2(x_{13}x_{14}+x_{23}x_{24})+x_{12}(x_{13}x_{24}+x_{14}x_{23}),\\
8\rho_3|\pi_3v_3|^2&=8-2(x_{12}^2+x_{13}^2+x_{23}^2)+2x_{12}x_{13}x_{23}.
\end{align*}
Up to the factor $\rho_n^l$, the kernel for $n=3$ is Musin's kernel with $v_1$ and $v_2$ as fixed points~\cite[Corollary~3.2]{Mus14}, written $P_l^{5,2}$ by de Laat, Machado, Oliveira and Vallentin~\cite[\S3.2]{dLMOV22}, the kernel for $n=4$ is the kernel $Q_l^{4}$ of Bachoc and Vallentin with $v_1$ as fixed point~\cite[Theorem~3.2]{BV08}, and the kernel for $n=5$ is that of the linear programming bound.

The kernels are weighted by polynomials in the inner products with and between the anchors. For integers $i,j,k\ge0$ and $v\in\R^5$ put
\[
\varphi_{ijk}(v)=x_{12}^k\,\bigl(2\langle v_1,v\rangle\bigr)^i\,\bigl(2\langle v_2,v\rangle\bigr)^j,
\]
so that $\varphi_{ijk}(v_3)=x_{12}^kx_{13}^ix_{23}^j$ and $\varphi_{ijk}(v_4)=x_{12}^kx_{14}^ix_{24}^j$. Fix $n$, $l$, a multiplier $g\in\{1,1-x_{12}^2\}$, which is nonnegative because $|x_{12}|\le1$, and a list of weights. Given the anchors, a weight $\alpha$ stands for a function $\omega_\alpha$ on the twenty lines, that is, on $v_1$, $v_2$ and the vectors $y_r$ on the other eighteen. A weight is either
\begin{itemize}
\item a triple $\alpha=(i,j,k)$ with $i+j\equiv l\pmod2$, for which $\omega_\alpha$ is $\varphi_\alpha/18$ at each $y_r$ and $0$ at the anchors, or
\item a pair $\alpha=(a,k)$ with $k\ge0$, where $a=2$ if $n=4$ and $a\in\{1,2\}$ if $n=5$, for which $\omega_\alpha$ is $x_{12}^k$ at $v_a$ and $0$ elsewhere; for $n=3$ there are no pairs.
\end{itemize}
For $l\ge1$ the other pairs would vanish, as $\pi_4v_1=0$ and $\pi_3v_1=\pi_3v_2=0$. Write $z_1,\dots,z_{20}$ for $v_1$, $v_2$ and the vectors $y_r$. Given the anchors, the matrix with entries
\[
g\sum_{r,t=1}^{20}\omega_\alpha(z_r)\,\omega_\beta(z_t)\,K_l^{(n)}(z_r,z_t)
\]
is positive semidefinite, since $g\ge0$ and the kernel is positive semidefinite, and so is its average over the anchors. To write its entries as conditional expectations of polynomials in $x$, note that $v_3$ and $v_4$ lie on two distinct lines among the other eighteen, and that adding the case $v_4=v_3$ with weight $1/18$ to this case with weight $17/18$ gives the average over two independent draws from the eighteen lines. So let $\Gamma$ be the matrix of polynomials with entries
\begin{equation}\label{eq:anchored}
\Gamma_{\alpha\beta}=\frac{g}{18}\Bigl(17\,K_l^{(n)}(v_3,v_4)\,\varphi_\alpha(v_3)\,\varphi_\beta(v_4)+K_l^{(n)}(v_3,v_3)\,\varphi_\alpha(v_3)\,\varphi_\beta(v_3)\Bigr)
\end{equation}
for two triples, and
\[
\Gamma_{\alpha\beta}=\Gamma_{\beta\alpha}=g\,K_l^{(n)}(v_a,v_3)\,x_{12}^k\,\varphi_\beta(v_3),\qquad
\Gamma_{\alpha\alpha'}=g\,K_l^{(n)}(v_a,v_{a'})\,x_{12}^{k+k'}
\]
for pairs $\alpha=(a,k)$ and $\alpha'=(a',k')$ and a triple $\beta$. For $n=3$, $l=0$ and $g=1$ the kernel is $1$, and the entry of $\Gamma$ at the triples $(0,0,k)$ and $(0,0,k')$ is $x_{12}^{k+k'}$, so that these entries of $\E\,\Gamma$ form the moment matrix $\bigl(\E\,x_{12}^{k+k'}\bigr)$ of $x_{12}$. Given the anchors, the conditional expectation of $\Gamma_{\alpha\beta}$ is the sum displayed above (\cref{app:validity}). For a triple with $i+j\not\equiv l\pmod2$, changing the sign of $v_3$ or of $v_4$ shows that only the second term of~\eqref{eq:anchored} can have nonzero expectation; we leave such triples out.

\needspace{4\baselineskip}
\begin{proposition}\label{prop:valid}
For every $Y$ as above, the matrix $\E\,\Gamma$ is symmetric and positive semidefinite.
\end{proposition}

The number of lines enters the program only through the factors in~\eqref{eq:anchored}, through~\eqref{eq:objective} and through the Delsarte inequalities below.

Changing the sign of $v_1$ or of $v_2$ shows that $\E\,\Gamma_{\alpha\beta}=0$ unless $\alpha$ and $\beta$ have the same parities of degree at the vertices $1$ and $2$, which are those of $(i+k,j+k)$ for a triple, of $(k+l,k)$ for a pair at $v_1$ and of $(k,k+l)$ for a pair at $v_2$. For each $n$, $l$ and $g$ we take as weights the triples with $i+j\le8-l$ and $i+j+k\le N$ and the pairs with $k\le N$, where $N=\lfloor(16-(6-n)l-\deg g)/2\rfloor$, so that all entries have degree at most $16$. The block of $\E\,\Gamma$ of each parity class is a constraint, except that for $n=3,5$ we omit the class $(1,0)$, which the exchange of $v_1$ and $v_2$ maps to the class $(0,1)$. \Cref{tab:kernels} lists the $68$ constraints.

\begin{table}[ht]
\caption{The constraints of anchored kernels, each for $g=1$ and $g=1-x_{12}^2$.}\label{tab:kernels}
\begin{tabular}{@{}cllcc@{}}
\toprule
$n$&$l$&weights&constraints&largest order\\
\midrule
$3$&$0,\dots,4$&triples&$16$&$45$\\
$4$&$1,\dots,8$ ($1,\dots,7$ if $g=1-x_{12}^2$)&triples, pairs at $v_2$&$28$&$34$\\
$5$&$1,\dots,8$&triples, pairs at $v_1$ and $v_2$&$24$&$38$\\
\bottomrule
\end{tabular}
\end{table}

\subsection{Moment matrices and the program}\label{sec:program-moments}

Two kinds of constraints remain. The Delsarte inequalities of degrees $2$ and $4$ are $S_2(Y)\ge0$ and $S_4(Y)\ge0$ from \cref{sec:intro-deficit}; since $S_k(Y)=20+380\,\E\,P_k(x_{12}/2)$, with $P_k=P_k^{(5)}$, they are linear in the variables. And for a polynomial $g$ in $x$ that is nonnegative for every $Y$ and a column $p$ of polynomials in $x$, the matrix $\E\,gpp^{\mathsf T}$ is positive semidefinite; for $g=1$ it is a moment matrix of $x$, otherwise a localizing matrix in the sense of Lasserre~\cite{Las01}. We use the multipliers
\[
1,\quad 1-x_{12}^2,\quad \Delta,\quad (1-x_{12}^2)(1-x_{34}^2),\quad (1-x_{13}^2)(1-x_{23}^2),\quad (1-x_{12}^2)\,\Delta,
\]
which are nonnegative because $|x_{kl}|\le1$ and $\Delta\ge0$. The columns are cut down by \cref{lem:symmetry}. Call the set of vertices at which a monomial has odd degree its odd set. For each multiplier we use the odd sets in \cref{tab:moments}, and the other odd sets are images of these under permutations of the vertices that fix the multiplier. For $(1-x_{12}^2)(1-x_{34}^2)$ the set $\{3,4\}$ is itself the image of $\{1,2\}$ under $(13)(24)$, so its four constraints repeat the four of $\{1,2\}$. Given $g$ and an odd set $T$, let $G$ be the group generated by those of the transpositions $(12)$ and $(34)$ that fix both $g$ and $T$, and let $\chi$ be a character of $G$. The column $p$ then consists of the polynomials $\sum_{\sigma\in G}\chi(\sigma)\,\sigma x^u$, divided by the order of the stabilizer of $x^u$ in $G$ so that $x^u$ has coefficient $1$, one for each orbit of $G$ on the monomials $x^u$ of odd set $T$ and of degree at most the degree $\deg p$ that \cref{tab:moments} gives for $g$, where this sum is not zero. This gives the $85$ constraints of \cref{tab:moments}.

\begin{table}[ht]
\caption{The moment and localizing matrices. Each multiplier has the odd sets $\emptyset$, $\{1,2\}$ and $\{1,2,3,4\}$ and those listed, and $p$ has entries of degree at most $\deg p$.}\label{tab:moments}
\begin{tabular}{@{}lclcc@{}}
\toprule
multiplier&$\deg p$&further odd sets&constraints&largest order\\
\midrule
$1$&$8$&&$12$&$142$\\
$1-x_{12}^2$&$7$&$\{1,3\}$, $\{3,4\}$&$17$&$217$\\
$\Delta$&$6$&&$12$&$52$\\
$(1-x_{12}^2)(1-x_{34}^2)$&$6$&$\{1,3\}$, $\{3,4\}$&$17$&$113$\\
$(1-x_{13}^2)(1-x_{23}^2)$&$6$&$\{1,3\}$, $\{3,4\}$, $\{1,4\}$&$10$&$113$\\
$(1-x_{12}^2)\,\Delta$&$5$&$\{1,3\}$, $\{3,4\}$&$17$&$59$\\
\bottomrule
\end{tabular}
\end{table}

In all, the program is
\[
\begin{aligned}
\text{maximize}\quad&190\,\E\bigl(x_{12}^2-x_{12}^4\bigr)\\
\text{subject to}\quad&20+380\,\E\,P_k(x_{12}/2)\ge0\quad\text{for }k=2,4,\\
&\E\,\Gamma\succeq0\quad\text{for the $68$ blocks of \cref{tab:kernels}},\\
&\E\,gpp^{\mathsf T}\succeq0\quad\text{for the $85$ matrices of \cref{tab:moments}},
\end{aligned}
\]
over the variables $m_u$, where $\E$ now stands for the linear map that takes $x^u$ to $m_u$. By \cref{prop:valid} and the remarks above, the moments of every $Y$ satisfy these $155$ constraints, and so the optimum of the program is an upper bound for $D(Y)$.

\section{The certificate}\label{sec:certificate}

Number the constraints of \cref{sec:program} by $j=1,\dots,155$, and let $M_j$ be the matrix of polynomials in $x$ whose expectation the $j$th constraint asks to be positive semidefinite: a block of $\Gamma$, or $gpp^{\mathsf T}$, or for the Delsarte inequalities the scalars
\[
M_1=\tfrac45\bigl(20+380\,P_2(x_{12}/2)\bigr)=95x_{12}^2-60,\qquad M_2=\tfrac8{21}\bigl(20+380\,P_4(x_{12}/2)\bigr),
\]
so that $\E M_1=\frac45S_2(Y)$ and $\E M_2=\frac8{21}S_4(Y)$. Let $R$ be the linear map on polynomials in $x$ that sends a monomial with odd degree at some vertex to $0$ and every other monomial to a fixed representative of its orbit under the permutations of the vertices. By \cref{lem:symmetry}, $\E\,R(p)=\E\,p$ for every polynomial $p$.

\needspace{4\baselineskip}
\begin{lemma}\label{lem:duality}
Let $Z_1,\dots,Z_{155}$ be real positive semidefinite matrices, $Z_j$ of the order of $M_j$, and write
\begin{equation}\label{eq:residual}
R\Bigl(190\bigl(x_{12}^2-x_{12}^4\bigr)+\sum_{j=1}^{155}\operatorname{tr}(Z_jM_j)\Bigr)=C_0+\sum_{u\ne0}C_ux^u,
\end{equation}
where $u$ runs over the exponent vectors of the nonconstant representatives. Then $D(Y)\le C_0+\sum_{u\ne0}|C_u|$ for every $Y$ as in \cref{sec:program}.
\end{lemma}

\begin{proof}
Since $\E M_j$ and $Z_j$ are positive semidefinite, $\E\operatorname{tr}(Z_jM_j)=\operatorname{tr}(Z_j\E M_j)\ge0$. So by~\eqref{eq:objective},
\[
D(Y)\le\E\Bigl(190\bigl(x_{12}^2-x_{12}^4\bigr)+\sum_j\operatorname{tr}(Z_jM_j)\Bigr)=C_0+\sum_{u\ne0}C_u\,\E\,x^u\le C_0+\sum_{u\ne0}|C_u|,
\]
because $|x_{kl}|\le1$ and hence $|\E\,x^u|\le1$.
\end{proof}

This is weak duality for the program of \cref{sec:program}, with the equations of the dual program relaxed.

Our certificate consists of integer matrices $F_1,\dots,F_{155}$, and we take $Z_j=2^{-86}F_jF_j^{\mathsf T}$, which is positive semidefinite whatever the $F_j$ are. The $F_j$ come from a numerical solution of the dual program (\cref{sec:intro-computations}), but no property of that solution is used. Computing the left side of~\eqref{eq:residual} exactly from the certificate~\cite{Record}, with the kernels expanded by the recurrence of \cref{lem:gegenbauer}, we find
\begin{align*}
C_0&=\frac{484145346608248815614212905193}{2^{94}\cdot3^4\cdot5\cdot7}=0.0086219024\ldots,\\
\sum_{u\ne0}|C_u|&=\frac{39486357039524040437916041}{2^{100}\cdot3^3\cdot5\cdot7}=3.2962\ldots\cdot10^{-8}.
\end{align*}
Their sum is
\[
\frac{6197084128399808554286187936095}{567\cdot2^{100}}=0.0086219354\ldots<0.008622,
\]
and so \cref{lem:duality} proves \cref{thm:bound}.

\section{The local theorem}\label{sec:local}

In this section and the next, $Y=(y_1,\dots,y_{20})$ satisfies the hypotheses of \cref{thm:local}. We write $T=(s_{ij})$ with $s_{ij}=2\langle y_i,y_j\rangle$ for the doubled Gram matrix, which is positive semidefinite of rank at most $5$, has diagonal $2$, and has $|s_{ij}|\le1$ for $i\ne j$. The rounded matrix $M$ has $M_{ii}=2$, $M_{ij}=0$ if $s_{ij}^2<1/2$ and $M_{ij}=\operatorname{sign}s_{ij}$ otherwise. Reordering the $y_i$ and changing some of their signs changes $T$ and $M$ by the same congruence with a signed permutation matrix, and does not change $D(Y)$. \Cref{sec:enumeration} proves the following.

\needspace{4\baselineskip}
\begin{proposition}\label{prop:enumeration}
The rounded matrix satisfies $M^2=8M$.
\end{proposition}

\subsection{The \texorpdfstring{$D_5$}{D5} lines}\label{sec:local-lines}

Assume $M^2=8M$. The eigenvalues of $M$ are then $0$ and $8$, and since $\operatorname{tr}M=40$, $M$ has rank $5$. So $M=XX^{\mathsf T}$ for a real $20\times5$ matrix $X$ whose rows $x_i$ have $|x_i|^2=2$ and $\langle x_i,x_j\rangle\in\{0,\pm1\}$ for $i\ne j$. The integral span of the $x_i$ is an integral lattice generated by vectors of squared length $2$, hence a root lattice, of rank $5$, and the $40$ vectors $\pm x_i$ are distinct roots of it. The root lattices of rank at most $5$ are orthogonal sums of lattices $A_m$, with $m(m+1)$ roots, and $D_m$ with $m\ge4$, with $2m(m-1)$ roots, and only $D_5$ has as many as $40$ roots; this is Anstreicher's argument~\cite[\S4]{Ans02}. So for some orthonormal basis $e_1,\dots,e_5$ the $x_i$ are, up to sign, the twenty vectors $e_a\pm e_b$ with $a<b$. We call a pair $\{i,j\}$ with $\langle x_i,x_j\rangle=\pm1$, that is, with $|M_{ij}|=1$, a contact. Each $x_i$ is in $12$ contacts and orthogonal to $7$ other $x_j$, so there are $120$ contacts and $70$ orthogonal pairs.

\begin{lemma}\label{lem:decomposition}
Let $\{i,j\}$ be an orthogonal pair. There are pairs $\{p_2,q_2\}$ and $\{p_3,q_3\}$ of indices and signs $\eta_t,\eta_t'$ such that
\[
x_i+x_j=\eta_2x_{p_2}+\eta_2'x_{q_2}=\eta_3x_{p_3}+\eta_3'x_{q_3},
\]
the six indices $i,j,p_2,q_2,p_3,q_3$ are distinct, and any two indices taken from different ones of the sets $\{i,j\}$, $\{p_2,q_2\}$, $\{p_3,q_3\}$ form a contact.
\end{lemma}

\begin{proof}
If $x_i$ and $x_j$ have the same support $\{a,b\}$, then $x_i+x_j=2\eta e_c$ with $c\in\{a,b\}$ and a sign $\eta$, and $2\eta e_c=\eta(e_c+e_d)+\eta(e_c-e_d)$ for each of the three coordinates $d\notin\{a,b\}$; we use two of them. If the supports are disjoint, $x_i+x_j=\sum_{c\in S}\theta_ce_c$ for a set $S$ of four coordinates, and the three ways to split $S$ into two pairs give three such expressions, one of which is the given one. In both cases two vectors from different expressions have exactly one coordinate of their supports in common, so they form a contact.
\end{proof}

\subsection{Rigidity}\label{sec:local-rigidity}

\begin{proposition}\label{prop:rigidity}
If $M^2=8M$, then $T=M$.
\end{proposition}

\begin{proof}
Let $E=T-M$, and let $H$ be the sum of $|E_{ij}|$ over the $120$ contacts. With each line $\R y_i$ matched to $\R x_i$, the proposition is a case of Theorem~6(2) of Nyam-Osor~\cite{NO26b}, by which, in our normalization, $T=M$ as soon as $|E_{ij}|\le2/59$ at every contact; the first step below gives $|E_{ij}|<1/32$ there. We give the proof in full. Its second step is his trace identity~\cite[Lemma~A]{NO26b}; \cref{lem:decomposition} replaces his computed bound on the orthogonal pairs, and the last step compares traces in place of his rank lemma~\cite[Lemma~B]{NO26b}.

First, $|E_{ij}|<1/32$ at every contact and $H\le80/2961$. At a contact $s=s_{ij}$ has $s^2\ge1/2$ and $d(s)=s^2(1-s^2)$ is at most $D(Y)\le\thr$. Since $x(1-x)>1/20$ for $1/2\le x\le47/50$, we get $s^2>47/50>(31/32)^2$ and $|s|>31/32$. Here $|E_{ij}|=1-|s|<1/32$, because $M_{ij}=\operatorname{sign}s$ and $|s|\le1$, and $d(s)=s^2(1+|s|)(1-|s|)\ge\frac{47}{50}\cdot\frac{63}{32}|E_{ij}|$. Summing over the contacts gives $H\le\frac1{20}\cdot\frac{1600}{2961}=\frac{80}{2961}$.

Second, put $P=M/8$, which is the orthogonal projection onto the column space of $M$, $Q=I-P$ and $N=QTQ$, which is positive semidefinite since $T$ is. Then $\operatorname{tr}N=H/4$. Both $T$ and $M$ have diagonal $2$, so $\operatorname{tr}E=0$. At a contact $M_{ij}E_{ij}=|s_{ij}|-1=-|E_{ij}|$; this uses $|s_{ij}|\le1$, that is, the hypothesis $|\langle y_i,y_j\rangle|\le1/2$. At an orthogonal pair $M_{ij}=0$. Hence $\operatorname{tr}(ME)=-2H$ and
\[
\operatorname{tr}N=\operatorname{tr}(QT)=40-\tfrac18\operatorname{tr}(MT)=40-\tfrac18\bigl(\operatorname{tr}M^2+\operatorname{tr}(ME)\bigr)=40-\tfrac18(320-2H)=\tfrac H4.
\]

Third, $|E_{ij}|\le H$ at every orthogonal pair $\{i,j\}$. Take the three expressions of $x_i+x_j$ given by \cref{lem:decomposition}, the first being $x_i+x_j$ itself, and let $u_1,u_2,u_3\in\R^{20}$ be their coefficient vectors, so that $X^{\mathsf T}u_t=x_i+x_j$ for $t=1,2,3$. Put $\alpha_t=u_t^{\mathsf T}Eu_t/2$; since $E$ has zero diagonal, $\alpha_t=\pm E_{p_tq_t}$, and $\alpha_1=E_{ij}$. For $t\ne t'$ the vector $\delta=u_t-u_{t'}$ has $X^{\mathsf T}\delta=0$, so $M\delta=P\delta=0$ and $Q\delta=\delta$. Hence $\delta^{\mathsf T}E\delta=\delta^{\mathsf T}T\delta=\delta^{\mathsf T}N\delta$, and expanding the left side gives
\[
\alpha_t+\alpha_{t'}=u_t^{\mathsf T}Eu_{t'}+\tfrac12\delta^{\mathsf T}N\delta.
\]
The three numbers $u_t^{\mathsf T}Eu_{t'}$ are signed sums of $E_{pq}$ over twelve distinct contacts, so the sum of their absolute values is at most $H$. Since $|\delta|^2=4$ and the largest eigenvalue of the positive semidefinite matrix $N$ is at most $\operatorname{tr}N=H/4$, we have $0\le\frac12\delta^{\mathsf T}N\delta\le H/2$. So $2\alpha_1=(\alpha_1+\alpha_2)+(\alpha_1+\alpha_3)-(\alpha_2+\alpha_3)$ lies in $[-3H/2,2H]$, and $|E_{ij}|=|\alpha_1|\le H$.

Fourth, $\|E\|_F^2\le2H^2+2\cdot70\,H^2=142H^2$, since the squares of the contact entries sum to at most $H^2$.

Finally, and only here, we use that $T$ has rank at most $5$. Its at most five nonzero eigenvalues sum to $\operatorname{tr}T=40$, so $\operatorname{tr}T^2\ge40^2/5=320=\operatorname{tr}M^2$, the last because $M^2=8M$. On the other hand, by the second step,
\[
\operatorname{tr}T^2=\operatorname{tr}M^2+2\operatorname{tr}(ME)+\|E\|_F^2=320-4H+\|E\|_F^2.
\]
So $4H\le\|E\|_F^2\le142H^2$, and either $H=0$ or $H\ge2/71>80/2961$. By the first step $H=0$, and by the third step $E=0$.
\end{proof}

\begin{proof}[Proof of \cref{thm:local}]
By \cref{prop:enumeration,prop:rigidity}, $T=M=XX^{\mathsf T}$. So the vectors $\sqrt2\,y_i$ and $x_i$ have the same Gram matrix, and some orthogonal map of $\R^5$ takes each $\sqrt2\,y_i$ to $x_i$. Its inverse takes $e_1,\dots,e_5$ to an orthonormal basis $e_1',\dots,e_5'$, and the lines $\R y_i$ are the twenty lines $\R(e_a'\pm e_b')$.
\end{proof}

\section{The enumeration}\label{sec:enumeration}

In this section $B=\thr$, the threshold of \cref{thm:local}. For a set $I$ of indices put $D(I)=\sum_{i<j\in I}d(s_{ij})$ and, for $i\in I$, $f_i(I)=\sum_{j\in I\setminus\{i\}}d(s_{ij})$. We order $Y$ so that for $m=20,19,\dots,2$ the vector $y_m$ has the largest $f_i([m])$ among $y_1,\dots,y_m$, where $[m]=\{1,\dots,m\}$; such an order is found by choosing $y_{20}$ first, then $y_{19}$, and so on. For $2\le n\le20$ put $b_n=Bn(n-1)/380$, and let $T_n$ and $M_n$ be the leading blocks of order $n$ of $T$ and $M$.

\begin{lemma}\label{lem:prefix}
For $2\le n\le20$, $D([n])\le b_n$.
\end{lemma}

\begin{proof}
For $m\ge3$, $f_m([m])$ is at least the mean $2D([m])/m$ of the $f_i([m])$, so $D([m-1])$, which is $D([m])-f_m([m])$, is at most $(m-2)D([m])/m$. Hence
\[
D([n])\le D([20])\prod_{m=n+1}^{20}\frac{m-2}{m}=\frac{D(Y)\,n(n-1)}{380}\le b_n.\qedhere
\]
\end{proof}

Let $\psi(x)=\frac12+\sqrt{\frac14-x}$ for $0\le x\le\frac14$, the larger root of $\psi(1-\psi)=x$.

\needspace{4\baselineskip}
\begin{lemma}\label{lem:radius}
Let $0<a_0\le\psi(B)$ and $r_*=b_n/a_0$. Then $\|T_n-M_n\|_F^2\le2r_*$.
\end{lemma}

\begin{proof}
Let $i<j\le n$ and $s=s_{ij}$. Since $s^2(1-s^2)=d(s)\le D(Y)\le B$, either $s^2\le1-\psi(B)$ or $s^2\ge\psi(B)$. If $M_{ij}=0$, then $s^2<1/2$, so $1-s^2\ge\psi(B)\ge a_0$ and $(T-M)_{ij}^2=s^2\le d(s)/a_0$. Otherwise $s^2\ge\psi(B)\ge a_0$, and $d(s)=s^2(1+|s|)(1-|s|)\ge a_0(1-|s|)^2$, so again $(T-M)_{ij}^2=(1-|s|)^2\le d(s)/a_0$. Summing over $i\ne j$ and applying \cref{lem:prefix} gives $\|T_n-M_n\|_F^2\le2D([n])/a_0\le2b_n/a_0$.
\end{proof}

\needspace{4\baselineskip}
\begin{corollary}\label{cor:tests}
If $r>0$ and $r^2>2r_*$, then for every principal submatrix $A$ of $M_n$ the matrix $A+rI$ is positive definite and $A-rI$ has at most five positive eigenvalues.
\end{corollary}

\begin{proof}
The operator norm of $T_n-M_n$ is at most its Frobenius norm, which is less than $r$. As $T_n$ is positive semidefinite of rank at most $5$, Weyl's inequalities show that $M_n+rI$ is positive definite and, when $n\ge6$, that the sixth largest eigenvalue of $M_n$ is less than $r$. By Cauchy's interlacing theorem both properties pass to principal submatrices, and a matrix of order at most $5$ has at most five positive eigenvalues.
\end{proof}

The enumeration takes $a_0=947213/10^6$, which is $\psi(B)$ rounded down to a multiple of $10^{-6}$, and $r_n=R_n/10^5$ with $R_n$ the least positive integer such that $R_n^2>2r_*\cdot10^{10}$. Starting from $\mathcal L_1=\{(2)\}$, it constructs for $n=2,\dots,20$ a list $\mathcal L_n$ of symmetric matrices of order $n$ with diagonal $2$ and off-diagonal entries $0,\pm1$. For each $A\in\mathcal L_{n-1}$ it runs through the columns $w\in\{0,\pm1\}^{n-1}$ whose first nonzero entry, if there is one, is $1$, choosing $w_1,w_2,\dots$ in turn. It abandons a partial column $w'=(w_1,\dots,w_i)$ as soon as the matrix
\[
A'=\begin{pmatrix}A_i&w'^{\mathsf T}\\w'&2\end{pmatrix},
\]
where $A_i$ is the leading block of order $i$ of $A$, fails one of the following two tests:
\begin{enumerate}[(a)]
\item $A'+r_nI$ is positive definite;
\item if $A_i-r_nI$ has five positive eigenvalues, then $A'-r_nI$ has at most five.
\end{enumerate}
The program confirms that $A_i+r_nI$ is positive definite and that $A_i-r_nI$ is nonsingular; the latter always holds, as $r_n$ lies in $(0,1)$ and a rational eigenvalue of an integer matrix is an integer. The two tests then ask that the Schur complement $2\pm r_n-w'(A_i\pm r_nI)^{-1}w'^{\mathsf T}$ of $A'\pm r_nI$ be positive, and not positive, respectively, and they are decided exactly: with $K=10^5A_i\pm R_nI$, the program computes $(\det K)^2$ times the Schur complement of $K$ in $10^5A'\pm R_nI$, an integer with the sign of the complement. When $A_i-r_nI$ has fewer than five positive eigenvalues, test~(b) holds and the program does not compute it. Each complete column $w$ gives the matrix $A_w$ obtained from $A$ by appending $w$ and the diagonal entry $2$. We call two matrices equivalent if one is obtained from the other by a simultaneous permutation of rows and columns and a switching, that is, a change of sign of some rows and of the same columns. Equivalent matrices $A_w$ are put in the same class, after a search that finds such a signed permutation and checks it entry by entry, and $\mathcal L_n$ contains one matrix of each class.

We find the radii and lists of \cref{tab:lists}, and that the matrix $M$ in $\mathcal L_{20}$ satisfies $M^2=8M$. Of the $1481$ matrices in the lists, $1469$ are positive semidefinite of rank at most $5$. Such a matrix of order $n$ is the Gram matrix of $n$ roots, on distinct lines, of a simply laced root system of rank at most $5$, since vectors with this Gram matrix generate an even lattice, whose vectors of norm $2$ form such a root system; conversely, every such Gram matrix passes both tests at every order, so its class is listed. The other twelve, at orders $6$ to $9$, are indefinite or of rank $6$, one of them equivalent to the Cartan matrix of $E_6$, and pass the tests only because $r_n>0$. Of the $1481$, $204$ are not equivalent to any principal submatrix of $M$, that is, do not come from the $D_5$ lines; one of them, in $\mathcal L_{15}$, is the Gram matrix of the fifteen positive roots of $A_5$, and from order $16$ on every matrix in the lists comes from the $D_5$ lines. The program, its output and a program that checks these counts are in the deposit~\cite{Record}.%

\begin{table}[ht]
\caption{The radii $r_n=R_n/10^5$ and the sizes of the lists $\mathcal L_n$.}\label{tab:lists}
\begin{tabular}{@{}l*{10}{r}@{}}
\toprule
$n$&$2$&$3$&$4$&$5$&$6$&$7$&$8$&$9$&$10$&$11$\\
\midrule
$R_n$&$2358$&$4083$&$5774$&$7455$&$9130$&$10803$&$12474$&$14144$&$15813$&$17482$\\
$|\mathcal L_n|$&$2$&$5$&$14$&$46$&$91$&$136$&$182$&$209$&$218$&$193$\\
\midrule
$n$&$12$&$13$&$14$&$15$&$16$&$17$&$18$&$19$&$20$\\
\midrule
$R_n$&$19151$&$20819$&$22487$&$24155$&$25823$&$27490$&$29158$&$30825$&$32492$\\
$|\mathcal L_n|$&$154$&$104$&$64$&$34$&$17$&$7$&$3$&$1$&$1$\\
\bottomrule
\end{tabular}
\end{table}

\begin{proof}[Proof of \cref{prop:enumeration}]
Order $Y$ as above. We show by induction on $n$ that after a signed permutation of $y_1,\dots,y_n$ the block $M_n$ lies in $\mathcal L_n$. This is clear for $n=1$. If it holds for $n-1$, with $M_{n-1}$ turned into $A\in\mathcal L_{n-1}$, apply the same signed permutation to $y_1,\dots,y_{n-1}$ and change the sign of $y_n$ if necessary. The sets $[m]$ with $m\ge n$ do not change, so \cref{lem:prefix,lem:radius} and \cref{cor:tests} still apply, and $M_n$ becomes $A_w$ for a column $w$ whose first nonzero entry, if any, is $1$. Each matrix $A'$ in the tests is the principal submatrix of $M_n$ on the rows $1,\dots,i$ and $n$, so by \cref{cor:tests} with $r=r_n$ every partial column of $w$ passes both tests. So the program reaches $A_w$, and $A_w$ is equivalent to a matrix of $\mathcal L_n$. For $n=20$ this shows that $M$ is equivalent to the matrix in $\mathcal L_{20}$, and so $M^2=8M$.
\end{proof}

\section{Configurations containing twenty points}\label{sec:size}

In this section $e_1,\dots,e_5$ is the standard basis of $\R^5$, and the roots are the $40$ vectors $\pm e_a\pm e_b$ with $a<b$. A signed frame is a set $F=\{s_1,\dots,s_{20}\}$ that contains exactly one of $r$ and $-r$ for every root $r$; there are $2^{20}$ of them.

\begin{proposition}\label{prop:frames}
Let $F=\{s_1,\dots,s_{20}\}$ be a signed frame, and let $Z\subset\R^5$ be a set of vectors of squared length $2$ such that $\langle z,z'\rangle\le1$ for distinct $z,z'\in Z$ and $\langle z,s_k\rangle\le1$ for all $z\in Z$ and all $k$. Then $|Z|\le20$.
\end{proposition}

The bound is attained by $Z=-F$.

\begin{proof}[Proof of \cref{thm:size}]
Let $y_1,\dots,y_{20}\in C$ be the twenty points. By \cref{thm:main} we may apply an orthogonal map and assume that the lines $\R y_i$ are the lines spanned by the roots. Then $F=\{\sqrt2\,y_1,\dots,\sqrt2\,y_{20}\}$ is a signed frame, and the set $Z$ of the vectors $\sqrt2\,z$ with $z\in C$ different from $y_1,\dots,y_{20}$ satisfies the hypotheses of \cref{prop:frames}, because any two distinct points of $C$ have inner product at most $1/2$. So $|C|\le20+|Z|\le40$.
\end{proof}

The signed permutations of the coordinates form a group of order $5!\cdot2^5=3840$. It permutes the roots and the pairs $\{r,-r\}$, and so acts on the signed frames, and if $g$ is in the group, \cref{prop:frames} for $F$ and for $gF$ are equivalent, by applying $g$ to $Z$. We find that the $2^{20}$ signed frames form $368$ orbits. So it suffices to prove \cref{prop:frames} for one frame in each orbit, and we do this with a certificate of the following kind for each of the $368$ frames. The deposit~\cite{Record} contains the certificates, a program that checks them in integer arithmetic, and a program that checks that every orbit contains one of the $368$ frames.

Let $S\subset\R^5$ be the sphere of squared radius $2$. For $j\ge0$ let $v_j(z)$ be the column of monomials in $z=(z_1,\dots,z_5)$ of degree at most $j$ in which $z_5$ has degree at most $1$. Every polynomial of degree at most $j$ agrees on $S$ with a linear combination of these monomials, obtained by replacing $z_5^2$ by $2-z_1^2-z_2^2-z_3^2-z_4^2$ repeatedly, which does not raise the degree, and the monomials of $v_j$ are linearly independent as functions on $S$, since a polynomial that vanishes on $S$ is a multiple of $|z|^2-2$.

The certificate is a two-point bound with a kernel that is not rotation-invariant, since the region of $S$ where $\langle z,s_k\rangle\le1$ for all $k$ is not. In \cref{lem:criterion} each point $z$ of $Z$ goes to a vector $u_z$ with $u_z^{\mathsf T}Wu_z=1$, where $W$ is the matrix of the kernel; any two of these vectors have $u_z^{\mathsf T}Wu_{z'}\le0$, and each has $b^{\mathsf T}u_z\ge1$ for a fixed vector $b$. So $|Z|\le b^{\mathsf T}W^{-1}b$, and the positive definiteness of the bordered matrix $L$ puts this below $21$. Nyam-Osor's proof of~\cite[Theorem~A3]{NO26b} uses a two-point bound with a rotation-invariant kernel and two types of points; here \cref{thm:main} fixes the twenty points, and the kernel and the multipliers $l_k$ below depend on them.

\begin{lemma}\label{lem:criterion}
Let $F=\{s_1,\dots,s_{20}\}$ be a signed frame and $j\ge0$. Let $A$ be a real symmetric matrix and $C_1,\dots,C_p$ real skew-symmetric matrices, indexed by the monomials of $v_j$, and put
\[
Q(z,w)=v_j(z)^{\mathsf T}Av_j(w),\qquad R_i(z,w)=v_j(z)^{\mathsf T}C_iv_j(w),\qquad q(z)=Q(z,z),
\]
\[
K(z,w)=\bigl(\langle z,w\rangle-1\bigr)\Bigl(Q(z,w)^2+\sum_{i=1}^pR_i(z,w)^2\Bigr).
\]
With $V=v_{2j+1}$, let $W$ be the symmetric matrix with $K(z,w)=V(z)^{\mathsf T}WV(w)$ for $z,w\in S$. Let $G_0,\dots,G_{20}$ be positive semidefinite matrices indexed by the monomials of $v_j$, put $l_0=1$ and $l_k(z)=1-\langle s_k,z\rangle$ for $1\le k\le20$, and let $b$ be the vector with
\[
b^{\mathsf T}V(z)=q(z)+\sum_{k=0}^{20}l_k(z)\,v_j(z)^{\mathsf T}G_kv_j(z)\qquad(z\in S).
\]
If $q$ is positive at some point of $S$ and the matrix
\[
L=\begin{pmatrix}W&b\\b^{\mathsf T}&21\end{pmatrix}
\]
is positive definite, then \cref{prop:frames} holds for $F$.
\end{lemma}

Such a matrix $W$ exists because $K$ has degree at most $2j+1$ in each argument, and it is symmetric because $K(z,w)=K(w,z)$.

\begin{proof}
Since $L$ is positive definite, so is $W$. For $z\in S$ the column $V(z)$ is nonzero, because it contains the constant monomial, and $R_i(z,z)=0$ because $C_i$ is skew-symmetric. Hence
\[
0<V(z)^{\mathsf T}WV(z)=K(z,z)=\bigl(|z|^2-1\bigr)q(z)^2=q(z)^2,
\]
so $q$ has no zero on $S$. As $S$ is connected and $q$ is positive at one point, $q>0$ on $S$.

Let $Z$ be as in \cref{prop:frames}, and suppose that it contains $21$ distinct vectors $z_1,\dots,z_{21}$. Put $u_h=V(z_h)/q(z_h)$ and $u=u_1+\dots+u_{21}$. Then
\[
u^{\mathsf T}Wu=\sum_{h,h'=1}^{21}\frac{K(z_h,z_{h'})}{q(z_h)\,q(z_{h'})}\le21,
\]
because the $21$ diagonal terms are $1$ and the others are at most $0$, as $\langle z_h,z_{h'}\rangle\le1$. Since $l_k(z_h)\ge0$ for all $k$ and $h$ and the $G_k$ are positive semidefinite,
\[
b^{\mathsf T}u=\sum_{h=1}^{21}\frac{1}{q(z_h)}\Bigl(q(z_h)+\sum_{k=0}^{20}l_k(z_h)\,v_j(z_h)^{\mathsf T}G_kv_j(z_h)\Bigr)\ge21.
\]
So the nonzero vector $(u,-1)$ has $(u,-1)L(u,-1)^{\mathsf T}=u^{\mathsf T}Wu-2b^{\mathsf T}u+21\le0$, which contradicts the positive definiteness of $L$. Hence $|Z|\le20$.
\end{proof}

In the certificates, $A$, the $C_i$ and the $G_k$ are integer matrices divided by a common positive integer $c$, so that $c^2L$ is an integer matrix. The program computes $W$ and $b$ exactly from the certificate, evaluates $q$ at the point $(1,1,0,0,0)$ of $S$, and tests the integer matrices $2^{40}c^2L$ and $2^{40}cG_k$ for positive definiteness, which is more than \cref{lem:criterion} asks of the $G_k$. It does so with the following lemma, which uses only integer operations; the factor $2^{40}$ makes the entries large against the multiple of the identity that the lemma gives away at each step.

\begin{lemma}\label{lem:integer-test}
Let $U$ be a symmetric integer matrix of order $m+1\ge1$, with last diagonal entry $\beta$, last column $(v,\beta)$ and leading block $U_0$ of order $m$. If $\beta>0$ and the integer matrix
\[
U_1=U_0-\lfloor vv^{\mathsf T}/\beta\rfloor-mI,
\]
with the floor taken entrywise, is positive definite or empty, then $U$ is positive definite.
\end{lemma}

\begin{proof}
Since $\beta>0$, $U$ is positive definite if the Schur complement $U_0-vv^{\mathsf T}/\beta$ is. This complement is $U_1+mI-\Phi$, where $\Phi=vv^{\mathsf T}/\beta-\lfloor vv^{\mathsf T}/\beta\rfloor$ is symmetric with entries in $[0,1)$. For $x\in\R^m$,
\[
x^{\mathsf T}\Phi x\le\Bigl(\sum_i|x_i|\Bigr)^2\le m\,x^{\mathsf T}x
\]
by the Cauchy--Schwarz inequality, so $mI-\Phi$ is positive semidefinite, and $U_0-vv^{\mathsf T}/\beta$ is positive definite if $U_1$ is.
\end{proof}

Applied repeatedly, down to the empty matrix, the lemma gives a sufficient test for positive definiteness in integer arithmetic. All $368$ certificates have $j=3$, so that $v_3$ has $50$ monomials, $V=v_7$ has $540$ and $L$ has order $541$. The number $p$ of skew-symmetric matrices is $0$ for $338$ of them, and $4$, $8$ and $12$ for $24$, $4$ and $2$ of them. For each of the $368$ certificates we find that $q(1,1,0,0,0)>0$ and that the test of \cref{lem:integer-test} succeeds for $2^{40}c^2L$ and every $2^{40}cG_k$, so that the hypotheses of \cref{lem:criterion} hold. This proves \cref{prop:frames}, and with it \cref{thm:size}.

\appendix

\section{Validity of the constraints}\label{app:validity}

This appendix proves the facts about the anchored kernels used in \cref{sec:program}, and \cref{prop:valid}. The other constraints of the program need no further proof: the Delsarte inequalities are those of \cref{sec:intro-deficit}, and for $g\ge0$ and every real vector $c$ we have $c^{\mathsf T}\bigl(\E\,gpp^{\mathsf T}\bigr)c=\E\,g\,(c^{\mathsf T}p)^2\ge0$.

\needspace{4\baselineskip}
\begin{lemma}\label{lem:gegenbauer}
Let $W\subseteq\R^5$ be a subspace of dimension $n\in\{3,4,5\}$ with orthogonal projection $\pi$, let $c\ge0$ and $l\ge0$, and put
\[
K(v,w)=c^l\,|\pi v|^l\,|\pi w|^l\,P_l^{(n)}\biggl(\frac{\langle\pi v,\pi w\rangle}{|\pi v|\,|\pi w|}\biggr),
\]
read as $0$ if $l\ge1$ and $\pi v$ or $\pi w$ is zero, and put $K=1$ everywhere if $l=0$.
\begin{enumerate}
\item For all $z_1,\dots,z_N\in\R^5$ the matrix $\bigl(K(z_r,z_t)\bigr)_{r,t=1}^N$ is positive semidefinite.
\item Define polynomials $\Omega_l$ in three variables by $\Omega_0=1$, $\Omega_1=(n-2)C$ and
\[
\Omega_{l+1}=(2l+n-2)\,C\,\Omega_l-l(l+n-3)\,XX'\,\Omega_{l-1},
\]
and put $h_l=(n-2)(n-1)\cdots(n+l-3)$. Then $K(v,w)=\Omega_l(X,X',C)/h_l$ with $X=c|\pi v|^2$, $X'=c|\pi w|^2$ and $C=c\langle\pi v,\pi w\rangle$.
\end{enumerate}
\end{lemma}

\begin{proof}
Let $f_1,\dots,f_\nu$ be a basis of the homogeneous harmonic polynomials of degree $l$ on $W$, orthonormal for the normalized surface measure on the unit sphere of $W$. By the addition formula~\cite[(4)]{BV08}, $\sum_mf_m(\xi)f_m(\eta)=\nu\,P_l^{(n)}(\langle\xi,\eta\rangle)$ for unit vectors $\xi,\eta\in W$. By homogeneity, $c^l\sum_mf_m(\pi v)f_m(\pi w)=\nu\,K(v,w)$ for all $v,w\in\R^5$, both sides being $0$ when $l\ge1$ and $\pi v$ or $\pi w$ is zero. So for real $a_1,\dots,a_N$,
\[
\sum_{r,t}a_ra_tK(z_r,z_t)=\frac{c^l}{\nu}\sum_m\Bigl(\sum_ra_rf_m(\pi z_r)\Bigr)^2\ge0,
\]
which proves the first part.

For the second, the normalized Gegenbauer polynomials satisfy
\[
(l+n-2)P_{l+1}^{(n)}(t)=(2l+n-2)\,t\,P_l^{(n)}(t)-l\,P_{l-1}^{(n)}(t).
\]
If $XX'>0$, put $q_l=(XX')^{l/2}P_l^{(n)}\bigl(C/\sqrt{XX'}\bigr)$, so that $K(v,w)=q_l$ by homogeneity. Then $(l+n-2)q_{l+1}=(2l+n-2)Cq_l-l\,XX'\,q_{l-1}$, and since $h_{l+1}=(n+l-2)h_l$ and $h_l=(n+l-3)h_{l-1}$, the products $h_lq_l$ satisfy the recurrence of $\Omega_l$, with the same initial values. By induction, every term of $\Omega_l$ is a multiple of $C^{l-2m}(XX')^m$ for some $m$. If $XX'=0$, then $C=0$, and both $K(v,w)$ and $\Omega_l(X,X',0)$ vanish for $l\ge1$.
\end{proof}

\needspace{4\baselineskip}
\begin{lemma}\label{lem:projections}
Let $v_1,v_2\in\R^5$ be linearly independent unit vectors, and let $\pi_3,\pi_4,\rho_3$ be as in \cref{sec:program-kernels}. For $v,w\in\R^5$,
\[
\rho_3\langle\pi_3v,\pi_3w\rangle=\det\begin{pmatrix}1&\langle v_1,v_2\rangle&\langle v_1,w\rangle\\\langle v_2,v_1\rangle&1&\langle v_2,w\rangle\\\langle v,v_1\rangle&\langle v,v_2\rangle&\langle v,w\rangle\end{pmatrix},\qquad
\langle\pi_4v,\pi_4w\rangle=\langle v,w\rangle-\langle v_1,v\rangle\langle v_1,w\rangle.
\]
\end{lemma}

\begin{proof}
Let $G$ be the Gram matrix of $v_1,v_2$, so that $\det G=\rho_3$, and let $b_v=(\langle v_1,v\rangle,\langle v_2,v\rangle)^{\mathsf T}$. The projection of $v$ onto the span of $v_1$ and $v_2$ has coordinates $G^{-1}b_v$, so $\langle\pi_3v,\pi_3w\rangle$ equals $\langle v,w\rangle-b_v^{\mathsf T}G^{-1}b_w$, and by the Schur complement formula the determinant is $\det G$ times this. The second identity holds because $\pi_4v=v-\langle v_1,v\rangle v_1$.
\end{proof}

By \cref{lem:gegenbauer} with $c=\rho_n$, $K_l^{(n)}(v,w)=\Omega_l(X,X',C)/h_l$ with $X=\rho_n|\pi_nv|^2$, $X'=\rho_n|\pi_nw|^2$ and $C=\rho_n\langle\pi_nv,\pi_nw\rangle$. Since every term of $\Omega_l$ is a multiple of $C^{l-2m}(XX')^m$, also $K_l^{(n)}(v,w)=\Omega_l(\lambda X,\lambda X',\lambda C)/(\lambda^lh_l)$ for $\lambda>0$. With $\lambda=2^{6-n}$ and $\langle v_k,v_l\rangle=x_{kl}/2$, \cref{lem:projections} makes $\lambda X$, $\lambda X'$ and $\lambda C$ polynomials in $x$ with integer coefficients when $v,w\in\{v_1,\dots,v_4\}$, those displayed in \cref{sec:program-kernels} among them.

\begin{proof}[Proof of \cref{prop:valid}]
Condition on $i_1$, $i_2$, $\epsilon_1$ and $\epsilon_2$, so that $v_1$, $v_2$, $g$, $x_{12}$ and the kernel $K=K_l^{(n)}$ are fixed, and let $J$ be the set of the other $18$ indices. Then $(i_3,i_4)$ is uniform among the $18\cdot17$ ordered pairs of distinct elements of $J$, and $\epsilon_3,\epsilon_4$ are independent uniform signs. The kernel $K(v,w)$ changes by the factor $(-1)^l$ when $v$ or $w$ changes sign, and $\varphi_{ijk}(v)$ by $(-1)^{i+j}=(-1)^l$. So the polynomials $K(v_3,v_4)\varphi_\alpha(v_3)\varphi_\beta(v_4)$, $K(v_3,v_3)\varphi_\alpha(v_3)\varphi_\beta(v_3)$ and $K(v_a,v_3)\varphi_\beta(v_3)$ do not depend on $\epsilon_3$ and $\epsilon_4$, and the conditional expectation of $\Gamma_{\alpha\beta}$ is
\begin{align*}
&\frac{g}{18}\Bigl(\frac{17}{18\cdot17}\sum_{\substack{r,t\in J\\r\ne t}}K(y_r,y_t)\varphi_\alpha(y_r)\varphi_\beta(y_t)+\frac1{18}\sum_{r\in J}K(y_r,y_r)\varphi_\alpha(y_r)\varphi_\beta(y_r)\Bigr)\\
&\qquad=\frac{g}{18^2}\sum_{r,t\in J}K(y_r,y_t)\varphi_\alpha(y_r)\varphi_\beta(y_t)
\end{align*}
for two triples, $\frac{g}{18}\sum_{t\in J}K(v_a,y_t)\,x_{12}^k\varphi_\beta(y_t)$ for a pair $\alpha=(a,k)$ and a triple $\beta$, and $gK(v_a,v_{a'})\,x_{12}^{k+k'}$ for two pairs. With $z_1,\dots,z_{20}$ as in \cref{sec:program-kernels}, these are the vectors $y_r$ with $r\in J$ together with $v_1$ and $v_2$, and in all three cases the conditional expectation of $\Gamma_{\alpha\beta}$ is the sum displayed before~\eqref{eq:anchored}. For real numbers $c_\alpha$ and $\omega=\sum_\alpha c_\alpha\omega_\alpha$, the quadratic form of that matrix at $(c_\alpha)$ is $g\sum_{r,t}\omega(z_r)\omega(z_t)K(z_r,z_t)\ge0$, by \cref{lem:gegenbauer}, since $g\ge0$; here $W_3$ has dimension $3$ because $v_1$ and $v_2$ are linearly independent. So the conditional expectation of $\Gamma$ is symmetric and positive semidefinite, and so is its average $\E\,\Gamma$. The constraints of \cref{sec:program-kernels} are principal submatrices of such matrices.
\end{proof}

\needspace{6\baselineskip}
\section{A distance distribution with deficit \texorpdfstring{$40/7$}{40/7}}\label{app:witness}

We prove the following statement of \cref{sec:intro-deficit} as Kawakami proves the corresponding statement for twenty-one lines~\cite[\S3]{Kaw26}.

\begin{proposition}\label{prop:witness}
Applied as in \cref{sec:intro-deficit}, the linear programming bound for the deficit and the three-point bound of Bachoc and Vallentin both equal $40/7$ at every degree at least $4$.
\end{proposition}

\begin{proof}
By~\eqref{eq:4075} they give at most $40/7$, so it suffices to exhibit a distance distribution of pairs and triples of forty points $\pm y_1,\dots,\pm y_{20}$ on $S^4$ that satisfies all their constraints and has deficit $40/7$. In order, we show that the pairs satisfy the constraints of the linear programming bound, that the triples give back the pairs and occur for three distinct unit vectors, and that the three-point constraints hold, in exact arithmetic for $l\le72$ and by diagonal dominance for $l\ge73$. The masses below are not integers, so the distribution comes from no configuration; its parameters were found by floating-point trials, and every number in it is checked in exact rational arithmetic.

Let $\tau_0=1/161$ and $\tau_1=7/29$, and let $n_0=3703/549$ and $n_1=6728/549$. In the distribution, every line has, among the other nineteen, mass $n_i$ of lines at squared inner product $\tau_i$ with it; we call $\tau_0$ and $\tau_1$ the two shells. Since
\[
n_0+n_1=19,\qquad n_0\tau_0+n_1\tau_1=3,\qquad n_0\tau_0^2+n_1\tau_1^2=\tfrac57,
\]
the sums $S_2$ and $S_4$ of \cref{sec:intro-deficit} vanish, and the deficit is $40/7$ by~\eqref{eq:4075}. The first two equations give $n_0$ and $n_1$ in terms of $\tau_0$ and $\tau_1$, and the third leaves one free parameter among $\tau_0$ and $\tau_1$. The constraints of the linear programming bound are $\sum_{c,c'}P_k(\langle c,c'\rangle)\ge0$, where the sum is over the ordered pairs of the forty points and $P_k=P_k^{(5)}$. They hold for odd $k$ by symmetry, and for even $k$ they say $1+n_0P_k(\sqrt{\tau_0})+n_1P_k(\sqrt{\tau_1})\ge0$. This is $0$ for $k=2,4$, and we check it in exact arithmetic for $k\le72$~\cite{Record}. For $k\ge73$ it follows from $|P_k(t)|\le2/\bigl((k+2)(1-|t|)\bigr)$, because $38/\bigl(75(1-\sqrt{7/29})\bigr)<1$. This bound holds because $P_k$ is the derivative of the Legendre polynomial $L_{k+1}$ divided by $(k+1)(k+2)/2$, and $(1-t^2)L_{k+1}'(t)=(k+1)\bigl(L_k(t)-tL_{k+1}(t)\bigr)$ with $|L_k|,|L_{k+1}|\le1$.

For triples, fix a line as anchor and consider ordered pairs of two further distinct lines whose squared inner products with the anchor are $\tau_i$ and $\tau_j$ and with each other $\tau_h$. The distribution gives this cell the mass $N_m$, where $m=i+j+h$. The product of the three inner products does not depend on the signs of the three vectors, and the distribution gives it the total $J_m$ over the cell, where
\begin{align*}
(N_0,N_1,N_2,N_3)&=\tfrac1{55156383}(1140753586,\,996551360,\,3562671112,\,4045061984),\\
(J_0,J_1,J_2,J_3)&=\tfrac1{60280200}(-301401,\,-2118199,\,9588599,\,339571401).
\end{align*}
That is, the cell carries mass $N_{ijh}^\pm=\frac12\bigl(N_m\pm J_m/\sqrt{\tau_i\tau_j\tau_h}\bigr)$ at product $\pm\sqrt{\tau_i\tau_j\tau_h}$; both are positive since $N_m^2\tau_i\tau_j\tau_h>J_m^2$. Since $N_{i+j}+N_{i+j+1}=n_in_j-[i=j]\,n_i$, where $[i=j]$ is $1$ if $i=j$ and $0$ otherwise, summing over $h$ gives back the pair distribution, and the triple distribution is symmetric under permutations of the three lines; for $i\le j$ these are three equations, and they fix $N_0,\dots,N_3$ up to one parameter. Every triple of inner products in the distribution between three distinct lines has a strictly diagonally dominant Gram matrix, so it occurs for three distinct unit vectors and lies in the domain of the triple distributions of~\cite[Theorem~6]{CW12}. So the constraints of~\cite[Theorem~6]{CW12} apply to the distribution, and by the marginal identities they become, for the forty points, the sums over ordered triples of points in the next paragraph.

The three-point constraints~\cite[Corollary~3.5]{BV08} ask that for each $l\ge0$ the sum over ordered triples $(e,c,c')$ of the forty points of the matrix with entries $u^av^bQ_l^4(u,v,t)$, where $u=\langle e,c\rangle$, $v=\langle e,c'\rangle$, $t=\langle c,c'\rangle$ and
\[
Q_l^4(u,v,t)=\bigl((1-u^2)(1-v^2)\bigr)^{l/2}P_l^{(4)}\Bigl(\frac{t-uv}{\sqrt{(1-u^2)(1-v^2)}}\Bigr),
\]
a polynomial in $u,v,t$ that gives its value also where $u$ or $v$ is $\pm1$, be positive semidefinite; the entries may be taken in this form by~\cite[Remark~3.4]{BV08}, and the symmetrization in~\cite{BV08} does not change the sum, as the distribution is symmetric. All anchors $e$ contribute the same matrix. For $l=0$ it has rank one. For $l\ge1$ the terms with $c$ or $c'$ equal to $\pm e$ vanish. Replacing $c$ by $-c$ multiplies $Q_l^4$ by $(-1)^l$; so if every point $c$ is replaced by the one of $\pm c$ with $\langle e,c\rangle>0$, the weight $u^a$ becomes $(1+(-1)^{a+l})u^a$, and the matrix becomes $A\Lambda_lA^{\mathsf T}$, where $A_{ap}=(1+(-1)^{a+l})\,\tau_p^{a/2}(1-\tau_p)^{l/2}$ and $\Lambda_l$ is the symmetric $2\times2$ matrix
\[
(\Lambda_l)_{ij}=[i=j]\,n_i+\sum_{h=0}^1\sum_\pm N_{ijh}^\pm\,P_l^{(4)}(\gamma_{ijh}^\pm),\qquad \gamma_{ijh}^\pm=\frac{\pm\sqrt{\tau_h}-\sqrt{\tau_i\tau_j}}{\sqrt{(1-\tau_i)(1-\tau_j)}},
\]
with $P_l^{(4)}(\cos\theta)=\sin((l+1)\theta)/((l+1)\sin\theta)$. The factor $1+(-1)^{a+l}$ keeps the entries with $a\equiv b\equiv l\pmod2$. These are the entries that do not change when the sign of any one of the three vectors changes, that is, when two of the three inner products change sign, and so the entries of the matrices $\widehat S_k^n$ that Cohn and Woo define for real projective space just before~\cite[Theorem~8]{CW12}; the constraints for the twenty lines therefore hold too. So it suffices that $\Lambda_l\succeq0$ for $l\ge1$. The matrix $\Lambda_l$ is a positive multiple of the matrix of~\cite[(2)]{Kaw26} for the two shells (his $t_i$, $z_{ijc}$ and $k$ are our $\sqrt{\tau_i}$, $\gamma_{ijh}^\pm$ and $l$), and we follow~\cite[\S3.2]{Kaw26} in bounding its tail by diagonal dominance. After multiplication by $l+1$ and by $\bigl(((1-\tau_i)(1-\tau_j))/(\tau_i\tau_j)\bigr)^{l/2}$ in entry $ij$, a congruence, the entries of $\Lambda_l$ are rational, since $(l+1)P_l^{(4)}$ is a polynomial with the parity of $l$ and the odd powers of $\sqrt{\tau_h}$ come with $J_m/\sqrt{\tau_i\tau_j\tau_h}$; we find in exact arithmetic that $\Lambda_l\succeq0$ for $l\le72$~\cite{Record}. For $l\ge73$, $|\gamma_{ijh}^\pm|\le\sqrt{\tau_1}/(1-\sqrt{\tau_1})<59/61$, so $|P_l^{(4)}(\gamma_{ijh}^\pm)|<4/(l+1)$, and the second term in row $i$ of $\Lambda_l$ has absolute row sum less than $18n_i\cdot4/(l+1)\le n_i$. So $\Lambda_l$ is diagonally dominant with positive diagonal, and positive semidefinite.
\end{proof}

\needspace{10\baselineskip}
\addtocontents{toc}{\protect\setcounter{tocdepth}{0}}
\section*{Declarations}\phantomsection\label{sec:declarations}

\subsection*{Use of AI}
The AI models Claude Fable~5.2 (Anthropic) and GPT-6.3 Astra (OpenAI) were used throughout the research, checking and writing of this work. The author takes full responsibility for its content.

\subsection*{Data availability}
The programs and data used in this paper, with instructions for rerunning them, are deposited at Zenodo~\cite{Record}.

\addtocontents{toc}{\protect\setcounter{tocdepth}{1}}
\bibliographystyle{amsalpha}
\bibliography{refs}

\end{document}